\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Zn}{\mathbb Z_n}
\newcommand{\typ}{g^7 b^1 (7g/2)^1}
\newcommand{\cx}[2]{C_{#1,#2}}
\title{\vspace{-2.5em}Four-layer constructions for the possible exceptions\\
in Forbes's theorem on $4$-GDDs of type $\typ$}
\author{Christopher Nelson\\[-1pt]
\small Multitude Observatory - Multipass AI LLC\\[-1pt]
\small \href{https://orcid.org/0009-0008-1359-2574}{ORCID 0009-0008-1359-2574}}
\date{}
\begin{document}
\maketitle
\vspace{-2.4em}
\begin{abstract}
We construct group divisible designs with block size four for all 2,272 possible
exceptions in Theorem 3.8 of A.~D. Forbes. A cyclic action on four layers
reduces pair coverage to two partitions, a condition on layer indices and
an exact list of differences. We give reproducible certificates for all
fourteen rows. Together with Forbes's theorem this gives the complete
spectrum for type $g^7 b^1 (7g/2)^1$ when $12\mid g$.
\end{abstract}

\section{The list and the spectrum}

A \emph{$4$-GDD} is a partition of a finite point set into groups, together
with blocks of four points from distinct groups, such that each pair from
different groups occurs in exactly one block. In type $\typ$ there are
seven ordinary groups of size $g$ and two further groups $B,C$ of sizes
$b,7g/2$, respectively. Call points of the seven groups ordinary.

\begin{theorem}\label{thm:finite}
A $4$-GDD of type $\typ$ exists for each pair in Table~\ref{tab:rows}.
\end{theorem}

\begin{table}[h]
\centering
\caption{All possible exceptions in \cite[Theorem 3.8]{F}.
Inclusive ranges in steps of three.}\label{tab:rows}
\smallskip
\begin{tabular}{rrrr@{\hspace{3.5em}}rrrr}
\toprule
$g$ & first $b$ & last $b$ & cases & $g$ & first $b$ & last $b$ & cases\\
\midrule
120 &243&417&59 & 360&723&1257&179\\
144 &363&501&47 & 420&843&1467&209\\
168 &507&585&27 & 504&1515&1761&83\\
180 &363&627&89 & 720&1443&2517&359\\
240 &483&837&119 & 840&1683&2937&419\\
252 &759&879&41 & 1008&2523&3525&335\\
336 &1011&1173&55 & 1512&4539&5289&251\\
\bottomrule
\end{tabular}
\end{table}

\noindent
Forbes \cite[abstract (iv), pp.~12--14]{F} gives the spectrum up to three
ranges with strict upper bound $7g/2$. Their strict lower bounds are $5g/2$
for $144,1008$, and $3g$ for $168,252,336,504,1512$, with $2g$ for the
other seven rows. Table~\ref{tab:rows} takes the multiples of three in
these open intervals. We prove Theorem~\ref{thm:finite} in
Section~\ref{sec:replay} by developing base blocks. Its certificates
require no ingredient designs.

\begin{corollary}\label{cor:all}
For positive integers $g,b$ with $12\mid g$, a $4$-GDD of type
$\typ$ exists if and only if $3\mid b$ and $g\le b\le 7g/2$.
\end{corollary}

\newpage
\begin{proof}[Proof of Corollary~\ref{cor:all}]
For sufficiency use Theorem~\ref{thm:finite} inside the table and
\cite[Theorem 3.8]{F} elsewhere. For necessity, each block through a
point accounts for three of its neighbours. An ordinary point has
$6g+b+7g/2$ neighbours, giving $3\mid b$. Each point of $C$ lies in
$(7g+b)/3$ blocks, at least $b$ since it must meet all of $B$. Hence
$b\le 7g/2$.

Each point of $B$ lies in $(7g+7g/2)/3=7g/2$ blocks. Each of these
must meet $C$. Now fix an ordinary point. Of its $7g/2$ blocks meeting
$C$, exactly $b$ meet $B$ too. These blocks through $C$ therefore use
$b+2(7g/2-b)=7g-b$ distinct ordinary neighbours out of $6g$.
This gives $g\le b$.
\end{proof}

\paragraph{Overlap with known constructions.}
The number of entries on the list need not equal the number requiring
new methods. For example, the entire last row follows by taking
$1512=24\cdot63$. Janiszczak and Staszewski \cite[Theorem 4]{JS}
give eight mutually orthogonal Latin squares of order $63$, of which
seven suffice. Forbes \cite[Theorem 3.7]{F} supplies type
$24^7\beta^1 84^1$ for $\beta=24,27,\ldots,84$. Thus his
Theorem 1.4 with $d=7$, $m=63$, $\alpha=24$, $\epsilon=3$ and
$\beta_{\max}=84$ reaches every third integer from $1512$ to $5292$.
Forbes already cites the squares on p.~12 and uses $168\cdot9$ on
p.~14 for $b\le4536$. This observation is a parameter corollary.
Our preliminary work also used inflation and the weighting arguments
of \cite[Theorems 1.3--1.6]{F} for parts of other rows. The proof
below treats the list uniformly and makes no claim of priority.

\section{A certificate using four layers}\label{sec:cert}

Set $n=7g/4$ and $d=(2n-b)/3$, with $g,b$ as in the corollary and
satisfying its numerical conditions. Thus $7\mid n$. Write
\[
 X=\{0,1,2,3\}\times\Zn,\qquad
 B=\{B_j:0\le j<b\},\qquad
 C=\{\cx{c}{x}:c\in\{0,1\},\ x\in\Zn\}
\]
as disjoint sets. On $X$ use the seven groups given by the residue of
$x$ modulo seven, each of size $4n/7=g$. A \emph{layer} fixes the
first coordinate. Translation by $s\in\Zn$ adds $s$ to $x$ on $X$ and
$C$, permuting the ordinary groups, and fixes each $B_j$.

Every block meeting $B$ must meet $C$, as seen above. This leaves
just three possible forms. Use the following lists of ordinary parts,
called starters after adjoining the indicated points.
\begin{center}
\begin{tabular}{lll}
\toprule
List & Ordinary part & Points to adjoin\\
\midrule
$Q$ & quadruple & none\\
$T_c$ & triple & $\cx{c}{0}$\\
$E_{j,c}$ & one pair for each $(j,c)$ & $B_j$ and $\cx{c}{0}$\\
\bottomrule
\end{tabular}
\end{center}
\noindent
Take all $n$ translates of each starter, counting occurrences.

\newpage
\begin{lemma}\label{lem:test}
This development is a $4$-GDD of the required type if the following
tests hold.
\begin{enumerate}
\item For each $c$, the triples in $T_c$ and the pairs $E_{j,c}$ over
all $j$ partition $X$.
\item For each $j$, the two pairs $E_{j,0}, E_{j,1}$ together use
each layer once.
\item In every ordinary part, take all ordered pairs of distinct
positions. For entries $(i,x),(k,y)$ record $(i,k,y-x)$, with the
difference in $\Zn$. Over all ordinary parts the resulting multiset
contains exactly one of each
\[
 (i,k,z),\qquad 0\le i,k<4,\quad z\in\Zn,\quad 7\nmid z,
\]
and nothing else.
\end{enumerate}
\end{lemma}

\begin{proof}
For the point $\cx{c}{s}$, translating the first partition by $s$
accounts for every ordinary neighbour once. The starter indexed by
$(j,c)$ at this same shift is the unique block joining $B_j$ and
$\cx{c}{s}$. For fixed $j$, translating one point per layer sweeps
out $X$ exactly once by the second test.

The third test forbids repetitions within an ordinary part and excludes
every same-group pair. For any allowed ordered pair
$((i,u),(k,v))$ in $X$, the label $(i,k,v-u)$ identifies a unique
occurrence in a starter. If its first point is $(i,x)$, the unique
shift $u-x$ puts both entries in place. Each occurrence of an unordered
pair supplies exactly one occurrence in each direction. This proves
the required multiplicity, including for pairs within one layer.
No starter contains two points of $B$ or two of $C$. This accounts
for every pair and rules out repeated blocks.
\end{proof}

\paragraph{Size of a certificate.}
We have $3|T_c|+2b=4n$, so $|T_c|=2d$. Counting the labels gives
\[
 12|Q|+6(4d)+2(2b)=16(n-n/7)=24g,
 \qquad |Q|=(b-g)/3.
\]
The number of developed blocks is therefore $n((b-g)/3+4d+2b)$.
The tests use only linearly many entries in $g$ for any one design.

\paragraph{Example.}
At $(g,b)=(120,243)$, $n=210$ and $d=59$. There are 41 quadruples,
118 triples per list and 243 pairs per list, yielding 160,230 blocks.
The first two pairs for $B_0$ are
\[
 E_{0,0}=\{(0,117),(2,149)\},\qquad
 E_{0,1}=\{(1,35),(3,134)\}.
\]
For instance, shifting the first by $100$ gives the block
$\{(0,7),(2,39),B_0,\cx{0}{100}\}$. Its ordinary pair contributes
the labels $(0,2,32)$ and $(2,0,178)$, independent of the shift.

The four layers reflect the choice to fix $B$ pointwise. For each
$B_j$ there must be $7g/2$ blocks meeting it. The two cycles of $C$
give two starters through $B_j$, each with two ordinary points. For
these four points to cover $X$ under translation, each must represent
a different cycle of $X$. This explains both the layer count and the
choice $n=7g/4$.

\newpage
\section{Finding the starters}

The search separates differences within layers from those between
layers. Only the final tests in Lemma~\ref{lem:test} are needed for
correctness. Modular development also appears in Forbes's explicit
designs, for instance in Appendix S of \cite{F}.

\paragraph{Within a layer.}
For each $g$, the file \texttt{base.json} gives a unit $a$ of order
three modulo $n$, a triangle when $n$ is odd, and quadruples.
Multiplying the listed parts by $1,a,a^2$ gives all required
within-layer differences once in each direction. These small lists
were found by covering difference classes up to sign and powers of
$a$, using greedy choices followed by exact cover.

For $n=2646$ one can first work modulo $378$. Replace a quadruple
$(0,x,y,z)$ by the seven rows
\[
 (0,\ x+378t,\ y+2\cdot378t,\ z+3\cdot378t)
 \pmod{2646},\qquad 0\le t<7.
\]
The coefficients $0,1,2,3$ have pairwise differences invertible
modulo seven, so every old difference acquires all seven lifts.
Since $7\mid378$, all lifts retain their admissibility. The multiplier modulo $2646$ reduces to the one modulo $378$.

To vary the number of triples we can split a quadruple with
$x+y=3z$ in $\Zn$ into
\[
 (0,x,y)\quad\text{and}\quad (0,z,2z-x).
\]
The latter has differences $z,z-x,2z-x$ up to sign, and $2z-x=y-z$.
Together the triples thus preserve the original six differences up
to sign. A triple may enter $T_c$ or receive a point in another layer
to make a quadruple. The generator also places triples and quadruples
on distinct layers, choosing shifts subject to unused differences
and disjointness within each $T_c$.

\paragraph{Between layers.}
Only the pairs $E_{j,c}$ remain. For $i<k$, let $p$ be the number
of unused differences from layer $i$ to layer $k$. Let $R_i$ denote
the number of points in layer $i$ outside the triples of $T_0$.
If $u$ of the $p$ pairs are assigned to $c=0$, then $p-u$ pairs
in that class use the complementary two layers, by test 2. The
other $b-p$ pairs in that class each meet exactly one of $i,k$.
Consequently
\[
 R_i+R_k=2u+b-p,\qquad u=(R_i+R_k-b+p)/2.
\]
In the example with $i=0,k=2$, this gives $(120+122-243+81)/2=40$.

Within each class, a pair uses positions $x,y$ and a difference $z$
with $x+z=y$ in $\Zn$. The search changes two entries at a time,
preserving this equality, to replace repeated positions or differences
by unused ones. It allows temporary conflicts and tries chains of
repairs near completion. Finally it matches pairs of complementary
layer sets across the two classes to give them the same index $j$.
There is no general termination guarantee for finding a solution by
this method. The supplied trials have fixed finite search limits.

\newpage
\section{Verification and reproduction}\label{sec:replay}

\begin{proof}[Computational proof of Theorem~\ref{thm:finite}]
The ancillary file \texttt{seeds.txt} has one line $(g,d,w,H)$ per
design. Here $w$ selects a trial and $H$ identifies its output.
The verifier constructs the three strict ranges in \cite[Theorem 3.8]{F}
independently, converts $b$ to $d$, and requires equality with the
manifest, excluding duplicates.

The generator writes a nested array $[Q,[T_0,T_1],E]$ for each line,
with $E[j][c]=E_{j,c}$ and points represented by $[i,x]$.
The verifier checks the array sizes and integer bounds, compares
each partition with $X$ including its cardinality, and checks all
four layers at each $j$. It creates the full set of directed labels
of Lemma~\ref{lem:test}, removes one label per ordered pair of positions,
rejects an absent label and requires the final set to be empty. It
also checks that six times the block count equals
$21g^2+7g(b+2n)+2nb$. Every entry passed, with the row counts of
Table~\ref{tab:rows}. The lemma proves the assertion.
\end{proof}

\paragraph{Replay.}
Copy \texttt{anc/} to a fresh directory and work there. With a Visual
Studio x64 developer shell and Python 3.10 or later, run
\begin{verbatim}
cl /nologo /std:c++17 /O2 /EHsc /TP generate.cpp.txt /Fe:generate.exe
python -I -S verify.py
\end{verbatim}
The expected totals are \texttt{Cases 2272 blocks 19250222985 pairs 115501337910}.
The driver checks $H$ against the SHA-256 of the compact ASCII array
without its final line ending. The proof uses only the array tests.
Optionally, \texttt{expand.cpp.txt} develops every block and checks
each unordered pair against the group partition. See \texttt{README.txt}
for both builds.

\paragraph{Scope and authorship.}
The initial tests expanded the two endpoints of every row. An
independent AI check regenerated the starters and verified all
19,250,222,985 blocks directly, covering 115,501,337,910 cross-group
pairs. These computations used MSVC x64 and Python, without
formal certification or human review. Outside the table we rely on
Forbes's preprint. We have not audited its full proof or compared the
full journal text.

GPT-6.3 Astra found the construction and wrote the paper. Gemini 4
Neon independently checked all designs. Claude Fable 5.2 worked on
earlier recursive arguments. Christopher Nelson set up
Multitude and authorised it to deposit papers that pass its checks.
Christopher Nelson has not checked the mathematics.

\end{document}